\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Every graph on 22 vertices has at least six nonpositive eigenvalues}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\numberwithin{equation}{section}

\newcommand{\NPO}{\mathrm{NPO}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\np}{n^+}
\newcommand{\nz}{n^0}
\newcommand{\nm}{n^-}
\newcommand{\need}{\mathrm{need}}
\newcommand{\file}[1]{\texttt{#1}}

\title[Nonpositive eigenvalues of graphs]{Every graph on 22 vertices has at least six nonpositive eigenvalues}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Let $\mathrm{NPO}(k)$ be the smallest number $n$ such that the adjacency matrix of every graph with at least $n$ vertices has at
least $k$ nonpositive eigenvalues. Charles, Farber, Johnson and Kennedy-Shaffer showed in 2013 that
$\mathrm{NPO}(k)=1,3,6,10,16$ for $k=1,\dots,5$ and that $\mathrm{NPO}(6)\ge22$, and they suspected that $\mathrm{NPO}(6)=22$. We prove this with
the help of a computer. So a graph with five negative eigenvalues has at most $16$ positive ones. In the proof, the
non-neighbors of a vertex of smallest degree span one of $45750$ graphs with at most four nonpositive eigenvalues, and
an exact search shows that none of them can be completed to a graph with $22$ vertices and only five nonpositive
eigenvalues. The same search finds exactly $28$ such graphs with $21$ vertices. From this we deduce by hand an upper bound
for $\mathrm{NPO}(7)$ that is good enough to prove a conjecture of Elphick and Wocjan from 2017: a graph with $n$ vertices
has at most $n-\lfloor8(n-1)/(n+8)\rfloor$ positive eigenvalues. Another consequence is that the sixth largest Laplacian
eigenvalue of a graph with at least $22$ vertices is not smaller than the $22$nd largest degree. Here the number $22$ is
best possible.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Positive and negative eigenvalues}

All graphs in this paper are finite and have no loops or multiple edges. The adjacency matrix $A(G)$ of a graph $G$ with the
vertices $1,\dots,n$ has the entry $1$ in row $i$ and column $j$ if $i$ and $j$ are adjacent, and $0$ otherwise. This is a
real symmetric matrix, so it has $n$ real eigenvalues, counted with multiplicity. Their sum is the trace of $A(G)$, which is
$0$. Hence every graph with at least one edge has positive and negative eigenvalues. We write $\np(G)$, $\nz(G)$ and
$\nm(G)$ for the numbers of positive, zero and negative eigenvalues of $A(G)$, and $k(G)=\nz(G)+\nm(G)$ for the number of
nonpositive ones. For example, the cycle $C_5$ has the eigenvalues $2$, $(\sqrt5-1)/2$ (twice) and $-(\sqrt5+1)/2$ (twice). So
three of its five eigenvalues are positive, and $k(C_5)=2$. The complete graph $K_5$ has the eigenvalue $4$ once and $-1$ four
times, so $k(K_5)=4$.

How many nonpositive eigenvalues must a graph with $n$ vertices have? If $H$ is an induced subgraph of $G$, then
$k(H)\le k(G)$. By Ramsey's theorem a large graph contains a large complete graph or a large graph without edges, so $k(G)$
tends to infinity with the number of vertices. Charles, Farber, Johnson and Kennedy-Shaffer \cite{CFJK} asked for the exact
relation. They define $\NPO(k)$ as \emph{the smallest number $n$ such that the adjacency matrix of any undirected graph with $n$
vertices or more has at least $k$ nonpositive eigenvalues}, and they prove that
\begin{equation}\label{eq:known}
  \NPO(1)=1,\quad\NPO(2)=3,\quad\NPO(3)=6,\quad\NPO(4)=10,\quad\NPO(5)=16,
\end{equation}
the last value with a computer. The graph $C_5$ shows that $\NPO(3)>5$. For $k\ge5$ they prove $\NPO(k)>k(k+1)/2$ with a graph
$W(k)$, whose vertices are $k$ points and the $k(k-1)/2$ pairs of these points. Any two points are adjacent, two pairs are
adjacent if they are disjoint, and a point is adjacent to the pairs that contain it. This graph has $k(k+1)/2$ vertices and
$k-1$ nonpositive eigenvalues. So $W(6)$ shows that $\NPO(6)\ge22$. In Sections~5 and~7 of \cite{CFJK} they write:
\begin{quote}
On 21 vertices, (we suspect that the exact value of $\NPO(6)$ is 22), there are 4 constructions similar to the $W$-graph. [...]
The major question is: What is the exact value of $\NPO(k)$ for each $k$?
\end{quote}

Elphick and Wocjan came to a similar question from bounds for the chromatic number. The eigenvalues of certain strongly
regular graphs led them to a conjecture, which we quote word for word. Here $n$ is the number of vertices.

\begin{conjecture}[Elphick and Wocjan {\cite[Conjecture 9]{EW}}]\label{conj:EW}
For any graph
\[
  \np\le n-\Bigl\lfloor\frac{8(n-1)}{8+n}\Bigr\rfloor .
\]
\end{conjecture}

There is equality for the Petersen graph ($n=10$, $\np=6$) and for the strongly regular graph with $16$ vertices of degree $5$,
where $\np=11$. Elphick and Wocjan tested the conjecture for all named graphs with up to $40$ vertices in the database of
Mathematica.

\subsection{Results}

\begin{theorem}\label{thm:main}
$\NPO(6)=22$: every graph with at least $22$ vertices has at least six nonpositive eigenvalues. Up to isomorphism there are
exactly $28$ graphs with $21$ vertices and five nonpositive eigenvalues.
\end{theorem}

By Corollary~\ref{cor:forms}(b) this means that a graph with five negative eigenvalues has at most $16$ positive ones.

\begin{theorem}\label{thm:EW}
$29\le\NPO(7)\le63$, and Conjecture~\ref{conj:EW} is true.
\end{theorem}

By \eqref{eq:known} the conjecture was known for $n\le27$. For larger $n$ it says that $\NPO(6)\le28$ and $\NPO(7)\le64$. The bound
$63$ is not the best one that is known. The companion paper \cite{I} deduces $\NPO(7)\le50$ from Theorem~\ref{thm:main} and a new
inequality for the positive eigenvalues of a graph. We keep the weaker bound here, because it has a short proof and is good enough for the
conjecture.

\begin{theorem}\label{thm:laplace}
Let $G$ be a graph with at least $22$ vertices, let $\lambda_1\ge\lambda_2\ge\cdots$ be the eigenvalues of its Laplacian
matrix and $d_1\ge d_2\ge\cdots$ its degrees. Then $\lambda_6\ge d_{22}$. There is a graph with $\lambda_6<d_{21}$.
\end{theorem}

The proof of Theorem~\ref{thm:main} is a computer proof. Sections~\ref{sec:degree} and~\ref{sec:search} describe it in such a
way that it can be repeated with other programs. The other proofs are short and use no computer, except that the bound
$\NPO(7)\le63$ needs one property of the $28$ graphs.

\subsection{Earlier results}\label{sec:earlier}

The question has other forms. Akbari, Cameron and Khosrovshahi \cite{ACK} considered the largest rank $f(t)$ of a graph with at
most $t$ negative eigenvalues. It is known that $f(t)=\NPO(t+1)-1$, see \cite[Section 5]{ABDLR} and \cite[Section 2]{EKPS}.
Torga\v{s}ev \cite{T} asked how the largest number $A_t$ of positive eigenvalues of a graph with $t$ negative ones grows, and
reported $A_1=1$, $A_2=3$ and $A_3=6$. This number is $f(t)-t$. So \eqref{eq:known} says that $A_4=11$, and
Theorem~\ref{thm:main} says that $A_5=16$. In December 2026 Acevedo, Blekherman, Debus, Lee and Riener \cite{ABDLR} wrote that
the values $f(t)$ are unknown for $t\ge5$, and that $21\le f(5)\le201$ follows from \cite{CFJK} and bounds for Ramsey numbers. Two
computer searches published on GitHub in October and November 2026, by Yorke \cite{Y} and by Kapoor \cite{Ka}, confirm that
$A_4=11$ and name the next case as open. Yorke also reports that heuristic searches for graphs with five negative eigenvalues
and without the eigenvalue $0$ ended at $21$ vertices.

For large $k$ the number $\NPO(k)$ is much larger than $k(k+1)/2$. Elphick, Kumar, Pragada and Spier \cite{EKPS} found graphs
without the eigenvalue $0$ in which the number of positive eigenvalues has the order of the power $7/3$ of the number of negative
ones. It is not known whether $\NPO(k)$ is bounded by a polynomial in $k$.

\section{Tools}\label{sec:tools}

For a real symmetric matrix $M$ let $\np(M)$, $\nz(M)$, $\nm(M)$ be the numbers of its positive, zero and negative eigenvalues,
and $k(M)=\nz(M)+\nm(M)$. We use three standard facts.
\begin{enumerate}
\item[(F1)] $k(M)$ is the largest dimension of a space $U$ such that $x^TMx\le0$ for all $x\in U$. In particular, if $N$ is
positive semidefinite, then $k(M+N)\le k(M)$.
\item[(F2)] Interlacing: if one row and the corresponding column of $M$ are deleted, then each of the numbers $k(M)$ and
$\np(M)$ stays the same or falls by $1$.
\item[(F3)] Haynsworth's formula \cite{H}: let $B$ be a nonsingular principal submatrix of $M=\bigl(\begin{smallmatrix}B&C\\
C^T&D\end{smallmatrix}\bigr)$. Then each of the numbers $\np$, $\nz$, $\nm$ of $M$ is the sum of the numbers of $B$ and of the
Schur complement $D-C^TB^{-1}C$.
\end{enumerate}
By (F2), $k(H)\le k(G)$ for every induced subgraph $H$ of a graph $G$. We put $f(t)=\NPO(t+1)-1$. This is the largest number of
vertices of a graph with $k(G)\le t$. By \eqref{eq:known} the values $f(0),\dots,f(4)$ are $0,2,5,9,15$.

\begin{lemma}\label{lem:nonneighbors}
Let $v$ be a vertex of a graph $G$, and let $H_v$ be the subgraph on the vertices that are different from $v$ and not adjacent to
$v$. Then $k(H_v)\le k(G)-1$. So if $G$ has $n$ vertices and $k(G)\le t$, then $H_v$ has at most $f(t-1)$ vertices, and the
degree of $v$ is at least $n-1-f(t-1)$.
\end{lemma}

\begin{proof}
The subgraph on $v$ and the vertices of $H_v$ has the eigenvalues of $H_v$ and in addition the eigenvalue $0$, because $v$ is
isolated in it.
\end{proof}

\begin{lemma}[{\cite[Lemma 2.3]{EKPS}}]\label{lem:singular}
A graph $G$ has an induced subgraph $S$ with $\np(G)+\nm(G)$ vertices such that $\np(S)=\np(G)$ and $\nm(S)=\nm(G)$. So if
$k(G)\le t$ and $z=\nz(G)$, then $G$ has at most $f(t-z)+z$ vertices.
\end{lemma}

\begin{proof}
A symmetric matrix of rank $r$ has a nonsingular principal submatrix of order $r$. For $A(G)$ this is $A(S)$ for an induced
subgraph $S$ with $r$ vertices. The Schur complement has rank $0$, so the first statement follows from (F3). Since
$k(S)=\nm(G)\le t-z$, we have $r\le f(t-z)$, and $G$ has $r+z$ vertices.
\end{proof}

\begin{corollary}\label{cor:forms}
\textup{(a)} If a graph has at least $17$ vertices and $k(G)\le5$, then $\nz(G)=0$ and $\nm(G)=5$.

\textup{(b)} If $\nm(G)=5$, then $\np(G)\le f(5)-5$.
\end{corollary}

\begin{proof}
(a) The numbers $f(5-z)+z$ for $z=1,\dots,5$ are $16,11,8,6,5$. So $z=0$ by Lemma~\ref{lem:singular}, and $\nm(G)\le4$ is
impossible because $f(4)=15$.

(b) The graph $S$ in Lemma~\ref{lem:singular} has $k(S)=5$ and hence at most $f(5)$ vertices.
\end{proof}

\begin{lemma}\label{lem:equal}
\textup{(a)} Let $S$ be an induced subgraph of $G$ with $k(S)=k(G)$. Then two different vertices of $G$ outside of $S$ never have
the same neighbors in $S$.

\textup{(b)} Let $v$ be a vertex of $G$, $H=H_v$ and $s=k(G)-1-k(H)$. If $t$ different neighbors of $v$ have the same neighbors in
$H$, then $t\le f(s+1)-1$.
\end{lemma}

\begin{proof}
Let $A=A(G)$, and let $e_w$ be the unit vector of a vertex $w$.

(a) By (F1) there is a space $U$ of dimension $k(S)$ of vectors that are $0$ outside of $S$, such that $x^TAx\le0$ for all
$x\in U$. Suppose that $w$ and $w'$ have the same neighbors in $S$. Then $u=e_w-e_{w'}$ satisfies $x^TAu=0$ for all $x\in U$, and
$u^TAu$ is $0$ or $-2$. So $x^TAx\le0$ on the space spanned by $U$ and $u$, and $k(G)\ge k(S)+1$.

(b) Let $T$ be the subgraph on the $t$ vertices. The space $U'$ of all vectors on $T$ with coordinate sum $0$ is orthogonal, with
respect to $A$, to all vectors on $H$ and $v$. If the quadratic form of $A$ has $q$ nonpositive eigenvalues on $U'$, then
$k(G)\ge k(H)+1+q$, so $q\le s$. Now add to $T$ a vertex $c$ that is adjacent to all vertices of $T$, and call the new graph $T'$.
For a vertex $w$ of $T$ the form of $A(T')$ on the span of $e_c$ and $e_w$ has one positive and one negative eigenvalue. The vectors
that are orthogonal to both have the form $x+\gamma(x)e_c$ with $x\in U'$, and there the value of the form is $x^TAx$, because
$x^TA(T')e_c=0$. So $k(T')=1+q\le1+s$. Since $T'$ has $t+1$ vertices, $t+1\le f(s+1)$.
\end{proof}

\section{The smallest degree}\label{sec:degree}

\begin{proposition}\label{prop:degree}
Let $G$ be a graph with $n$ vertices and $k(G)\le5$, and let $d$ be its smallest degree. If $n=22$, then $6\le d\le14$. If $n=21$,
then $5\le d\le13$.
\end{proposition}

\begin{proof}
The lower bounds are Lemma~\ref{lem:nonneighbors} with $f(4)=15$. By Corollary~\ref{cor:forms}(a), $G$ has $n-5$ positive and five
negative eigenvalues. Let $L$ be the largest eigenvalue and $P$ the sum of the other $n-6$ positive ones. The sum of all eigenvalues
is $0$, so the absolute values of the negative ones have the sum $L+P$. The sum of the squares of all eigenvalues is the trace of
$A(G)^2$, that is $na$, where $a$ is the mean degree. It is well known that $d\le a\le L\le n-1$. With the inequality of Cauchy and
Schwarz we get
\begin{equation}\label{eq:squares}
  L^2+\frac{P^2}{n-6}+\frac{(L+P)^2}5\le na\le nL .
\end{equation}
The determinant of $A(G)$ is a whole number different from $0$. By the inequality between the arithmetic and the geometric mean,
\begin{equation}\label{eq:det}
  1\le|\det A(G)|\le L\Bigl(\frac P{n-6}\Bigr)^{n-6}\Bigl(\frac{L+P}5\Bigr)^5 .
\end{equation}
With $s=L+P$ and $c=5/(n-6)$ inequality \eqref{eq:squares} becomes
\begin{equation}\label{eq:s}
  s^2+cP^2\le5L(n-L).
\end{equation}

Let $L\ge L_0\ge n/2$, and let $P_0>0$ be a number for which \eqref{eq:s} is false with $L=L_0$ and $P=P_0$. If we keep $P$ and
increase $L$, the left side of \eqref{eq:s} grows and the right side falls. Hence $P<P_0$. Now let $s_0=L_0+P_0$. If we keep $s=s_0$
and increase $L$ from $L_0$, then $P$ falls, and the difference of the two sides, $s^2+c(s-L)^2-5L(n-L)$, has the derivative
$10L-5n-2cP$. This is positive if $10L_0>5n+2cP_0$, which is true in the three cases below. So \eqref{eq:s} is false for $s=s_0$, and
also for larger $s$, and hence $s<s_0$. If $L_0\le L\le L_1$, then \eqref{eq:det} gives
\begin{equation}\label{eq:value}
  1\le L_1\Bigl(\frac{P_0}{n-6}\Bigr)^{n-6}\Bigl(\frac{s_0}5\Bigr)^5 .
\end{equation}

Let $n=22$. With $L_0=15$, $L_1=21$ and $P_0=7.53$ the left side of \eqref{eq:s} is larger than $525=5L_0(n-L_0)$, and the right side
of \eqref{eq:value} is smaller than $0.23$. So $d\le L<15$.

Let $n=21$. With $L_0=14.5$, $L_1=20$ and $P_0=6.85$ the left side of \eqref{eq:s} is larger than $471.25$, and the right side of
\eqref{eq:value} is smaller than $0.23$. With $L_0=14$, $L_1=14.5$ and $P_0=7.69$ the two numbers are larger than $490$ and smaller
than $0.99$. So $d\le L<14$.
\end{proof}

A vertex of smallest degree $d$ has $h=n-1-d$ non-neighbors. In both cases $7\le h\le15$.

\section{The search}\label{sec:search}

\subsection{The graphs with at most four nonpositive eigenvalues}\label{sec:lists}

Let $v$ be a vertex of smallest degree of a graph $G$ with $n\in\{21,22\}$ vertices and $k(G)\le5$. By
Lemma~\ref{lem:nonneighbors} the graph $H=H_v$ satisfies $k(H)\le4$. So we first need a list of all graphs with $k(H)\le4$, up to
isomorphism. If we delete a vertex of smallest degree from such a graph with $m+1$ vertices, we get such a graph with $m$ vertices.
The program \file{lists.cpp} therefore takes every graph in the list for $m$ vertices and adds a new vertex in all $2^m$ ways.
It keeps the graphs with $k\le4$ in which the new vertex has the smallest degree, and detects isomorphic copies by canonical forms.
Table~\ref{tab:lists} shows the result. There is no graph with $16$ vertices, which proves again that $\NPO(5)=16$. With $1$, $2$ and
$3$ instead of $4$ the largest graphs have $2$, $5$ and $9$ vertices. So the proof does not depend on the earlier computation of the
values \eqref{eq:known}. The second line of the table agrees with the census in \cite{Y}.

\begin{table}[ht]
\centering\small
\begin{tabular}{lrrrrrrrrrrrrr}
\toprule
vertices & $\le4$ & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16\\
\midrule
graphs with $k\le4$ & 18 & 33 & 132 & 659 & 3845 & 10429 & 14429 & 10810 & 4473 & 993 & 110 & 2 & 0\\
with $\nz=0$, $\nm=4$ & 0 & 1 & 17 & 295 & 3648 & 10384 & 14422 & 10810 & 4473 & 993 & 110 & 2 & 0\\
\bottomrule
\end{tabular}
\caption{The number of graphs with at most four nonpositive eigenvalues, up to isomorphism.}
\label{tab:lists}
\end{table}

There is a simple test that no graph is missing. Let $l_m$ be the number of graphs with $k\le4$ on the vertices $1,\dots,m$, where
isomorphic graphs are counted separately. If the list for $m+1$ vertices is complete, then $l_{m+1}$ is the sum of
$(m+1)!/|\Aut(H)|$ over this list. If we delete the vertex $m+1$, we see that $l_{m+1}$ is also the sum of $e(H)\,m!/|\Aut(H)|$ over the
list for $m$ vertices, where $e(H)$ is the number of ways to add a vertex to $H$ such that $k\le4$. If a graph were missing, the first
sum would be smaller than the second one. The program computes both sums, and they agree for all $m$.

\subsection{How a graph is completed}\label{sec:rules}

Now let $H$ be one of the $45750$ graphs in the list with $7\le h\le15$ vertices, let $n$ be $22$ or $21$ and $d=n-1-h$. We look for
all graphs $G$ with $n$ vertices, $k(G)\le5$ and smallest degree $d$ that have a vertex $v$ of degree $d$ with $H_v=H$. The program
\file{search.cpp} starts with the graph $S$ that consists of $H$ and the isolated vertex $v$, and adds the $d$ neighbors of $v$ one
after the other. At every moment $S$ is meant to be an induced subgraph of $G$, and $r$ is the number of missing vertices. A
\emph{candidate} is a set $b$ of vertices of $S$ with $v\in b$. It stands for a missing vertex whose neighbors in $S$ are the
elements of $b$. The program keeps a list of all candidates that can still occur. At the beginning these are the $2^h$ sets
$c\cup\{v\}$, where $c$ is a set of vertices of $H$. The following rules are used.

\emph{Signs.} We write $S+b$ for the graph $S$ with an additional vertex whose set of neighbors is $b$. A candidate is dropped if
$k(S+b)>5$. If $k(S)\le4$, this cannot happen. If $k(S)=5$ and $\nz(S)=0$, then (F3) shows that a candidate is kept if and only if
\begin{equation}\label{eq:schur}
  -b^TA(S)^{-1}b>0,
\end{equation}
where $b$ also denotes the vector with the entries $1$ for the elements of $b$ and $0$ for the other vertices. If $\nz(S)>0$, then (F3)
is used with a nonsingular principal submatrix of $A(S)$ of the same rank.

\emph{Degrees.} For a vertex $x\ne v$ of $S$ let $\need(x)$ be $d$ minus the degree of $x$ in $S$. At least $\need(x)$ of the missing
vertices are adjacent to $x$. If $\need(x)>r$ for some $x$, then $S$ cannot be completed. If $\need(x)=r$, then all candidates that do
not contain $x$ are dropped. A candidate with $|b|+r-1<d$ is dropped as well, because the new vertex would have a degree below $d$.

\emph{Groups.} Let $S_0$ be the first of the graphs on the way to $S$ with $k(S_0)=5$, if there is one. By Lemma~\ref{lem:equal}(a) two
missing vertices never have the same neighbors in $S_0$. So the candidates with the same intersection with $S_0$ form a group, and at
most one of them can be used. If there are fewer than $r$ groups, or for some $x$ fewer than $\need(x)$ groups with a candidate that
contains $x$, then $S$ cannot be completed. As long as $k(S)\le4$, every candidate is a group of its own that can be used several times,
and we only ask that some candidate contains $x$ if $\need(x)>0$.

\emph{Branching.} Among the vertices $x\ne v$ with $\need(x)>0$ we take one for which the number of groups with a candidate that contains
$x$ is smallest. Some missing vertex is adjacent to $x$. The candidates $b$ that contain $x$ are tried one after the other: the new
graph is $S+b$, and its list consists of the sets $b'$ and $b'\cup\{w\}$, where $w$ is the new vertex and $b'$ runs through the present
list including $b$, as far as they pass the test of signs. After $b$ has been tried, it is dropped from the present list. We stop as
soon as fewer than $\need(x)$ groups with a candidate that contains $x$ are left. If no vertex has $\need(x)>0$, then all candidates are
tried in this way, until fewer than $r$ groups are left.

\emph{Room.} This rule is used only for the $613$ graphs $H$ with $\nz(H)>0$ or $k(H)=3$. (Since $h>f(2)$, we have $k(H)\ge3$.) At most
$r-\max(0,\need(x))$ of the missing vertices are not adjacent to a given vertex $x$ of $H$. On the other hand, a missing vertex that
stands for $b$ is not adjacent to $h-|b\cap H|$ vertices of $H$, and by Lemma~\ref{lem:equal}(b) the same set $b\cap H$ occurs at most
once if $k(H)=4$ and at most $f(2)-1=4$ times if $k(H)=3$. So $S$ cannot be completed if the $r$ smallest of the numbers $h-|b\cap H|$,
counted with this multiplicity, have a sum larger than $\sum_x(r-\max(0,\need(x)))$, where $x$ runs through the vertices of $H$.

\begin{proposition}\label{prop:complete}
The search for $H$ finds every graph $G$ with $n$ vertices, $k(G)\le5$ and smallest degree $d$ that has a vertex $v$ of degree $d$ with
$H_v=H$.
\end{proposition}

\begin{proof}
Suppose that $S$ is an induced subgraph of $G$ that contains $H$ and $v$, that $r\ge1$ vertices are missing, and that for each missing
vertex the set of its neighbors in $S$ is in the list. This is true at the beginning. The rules do not stop here, and they drop none of
these sets. If a vertex $x$ was chosen, at least one missing vertex is adjacent to $x$. Among these missing vertices (or among all of
them, if there is no $x$) let $w$ be the one whose set $b$ comes first in the list. When $b$ is tried, no set of a missing vertex has
been dropped, because the sets that were dropped before are among those that are tried, and they come earlier in the list. So $S+b$ is an
induced subgraph of $G$, and its list contains the sets of all other missing vertices. After $d$ steps we have $S=G$.
\end{proof}

All decisions depend on the signs of determinants of matrices of order at most $22$ with entries $0$ and $1$. For example, the left
side of \eqref{eq:schur} is $\det A(S+b)/\det A(S)$. By Hadamard's inequality such a determinant of order $m$ is at most
$(m+1)^{(m+1)/2}/2^m$ in absolute value, and for $m\le22$ this is less than $1.1\cdot10^9$. The program computes modulo the prime number
$p=2^{32}-5$. Since $p/2$ is larger than this bound, the residue of a determinant determines the determinant and its sign. So there are
no rounding errors.

\subsection{Results}\label{sec:results}

Table~\ref{tab:search} shows the results. For $n=22$ nothing is found. By Propositions~\ref{prop:degree} and~\ref{prop:complete} this
proves that $\NPO(6)=22$. For $n=21$ the search finds $28$ graphs up to isomorphism.

\begin{table}[ht]
\centering\small
\begin{tabular}{rrrrrrrr}
\toprule
 & & & \multicolumn{2}{c}{$n=22$} & \multicolumn{3}{c}{$n=21$}\\
\cmidrule(lr){4-5}\cmidrule(lr){6-8}
$h$ & graphs $H$ & special & graphs $S$ & found & graphs $S$ & found & classes\\
\midrule
7 & 659 & 364 & 0.7 & 0 & 1.3 & 0 & 0\\
8 & 3845 & 197 & 8.8 & 0 & 11.3 & 0 & 0\\
9 & 10429 & 45 & 21.9 & 0 & 25.3 & 0 & 0\\
10 & 14429 & 7 & 25.5 & 0 & 27.9 & 0 & 0\\
11 & 10810 & 0 & 21.5 & 0 & 24.3 & 0 & 0\\
12 & 4473 & 0 & 13.6 & 0 & 18.0 & 1 & 1\\
13 & 993 & 0 & 5.9 & 0 & 12.7 & 47 & 6\\
14 & 110 & 0 & 1.8 & 0 & 6.1 & 84 & 13\\
15 & 2 & 0 & 0.2 & 0 & 0.6 & 112 & 8\\
\midrule
all & 45750 & 613 & 99.9 & 0 & 127.6 & 244 & 28\\
\bottomrule
\end{tabular}
\caption{The search. The column \emph{special} counts the graphs $H$ with $\nz(H)>0$ or $k(H)=3$. The columns \emph{graphs $S$} give
the number of graphs $S$ that were visited, in millions.}
\label{tab:search}
\end{table}

We made three tests.

(1) The number $5$ is a parameter of the program. With $4$ instead of $5$, and with the graphs with $k\le3$ in the place of $H$, it has
to find the graphs of Table~\ref{tab:lists}, which were made in another way. For $n=6,7,\dots,16$ it finds exactly the graphs of the
list.

(2) If $k(H)=4$, then the $d$ neighbors of $v$ have different neighbors in $H$, and the search finds every solution for the fixed graph
$H$ exactly once. The solutions that give the same pair $(G,v)$ up to isomorphism form an orbit of $\Aut(H)$, and the number of its
elements is $|\Aut(H)|$ divided by the number of automorphisms of $G$ that fix $v$. Therefore a graph $G$ must be found exactly
$\sum_v|\Aut(H_v)|/|\Aut(G)|$ times, where $v$ runs through the vertices of smallest degree with $k(H_v)=4$. The program
\file{classes.cpp} confirms this for every graph that was found, for $n=21$ and in test (1).

(3) A second set of programs, which shares no code with the first one, gives the same results. It makes the lists with the programs of
\file{nauty} \cite{MP}. In the search it first adds the neighbor of $v$ with the fewest non-neighbors in $H$, uses the automorphisms of
$H$, and computes with determinants in whole numbers.

\section{The graphs with 21 vertices}\label{sec:order21}

Table~\ref{tab:order21} describes the $28$ graphs with $21$ vertices and five nonpositive eigenvalues. The ancillary file
\file{graphs.json} contains them. Number 28 is $W(6)$. If the six points in the definition of $W(6)$ do not form one complete graph, but
two disjoint ones with $5+1$, $4+2$ or $3+3$ vertices, we get the numbers 2, 12 and 23. These are the similar constructions of
\cite{CFJK}. A fifth graph in \cite{CFJK} consists of $K_5$ and of the strongly regular graph with $16$ vertices of degree $5$, and each
vertex of $K_5$ is adjacent to $8$ of the $16$ vertices, which span four disjoint edges. There are two graphs of this form in the table,
the numbers 7 and 18. They have the same eigenvalues, as was noticed in \cite{Y}. We have not found the other $22$ graphs in the
literature. It is remarkable that the determinant of the adjacency matrix is $-20$ for the six graphs just mentioned and $-4$ for all
others.

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{rrrl@{\qquad}rrrl}
\toprule
no. & edges & $|\Aut|$ & degrees & no. & edges & $|\Aut|$ & degrees\\
\midrule
1 & 84 & 4 & $5,7^{2},8^{13},9^{5}$ & 15 & 85 & 12 & $6^{2},7^{6},8^{4},9^{8},12$\\
2 & 85 & 120 & $5,8^{15},9^{5}$ & 16 & 89 & 12 & $6,7^{6},8^{2},9^{8},10^{3},12$\\
3 & 86 & 48 & $5^{2},7^{6},9^{12},12$ & 17 & 89 & 8 & $6^{5},7^{2},8^{8},10,12^{5}$\\
4 & 86 & 6 & $5,8^{13},9^{7}$ & 18 & 90 & 120 & $6^{5},8^{10},10,12^{5}$\\
5 & 89 & 24 & $5,6^{4},8^{10},9,12^{5}$ & 19 & 91 & 12 & $6^{5},8^{9},9,11,12^{5}$\\
6 & 89 & 6 & $5,6,7^{9},8,9^{4},12^{5}$ & 20 & 91 & 12 & $6,7^{9},8,9^{5},12^{5}$\\
7 & 90 & 120 & $5,7^{10},9^{5},12^{5}$ & 21 & 91 & 4 & $6^{4},7,8^{9},9,10,12^{5}$\\
8 & 91 & 4 & $5,7^{9},8,9^{4},10,12^{5}$ & 22 & 80 & 4 & $7^{8},8^{13}$\\
9 & 81 & 16 & $6^{2},7^{2},8^{17}$ & 23 & 81 & 72 & $7^{6},8^{15}$\\
10 & 81 & 8 & $6^{2},7^{2},8^{17}$ & 24 & 82 & 2 & $7^{6},8^{13},9^{2}$\\
11 & 81 & 4 & $6^{2},7^{2},8^{17}$ & 25 & 86 & 8 & $7^{10},9^{10},12$\\
12 & 82 & 48 & $6^{2},8^{19}$ & 26 & 89 & 16 & $7^{2},8^{13},10^{6}$\\
13 & 83 & 6 & $6^{2},8^{17},9^{2}$ & 27 & 94 & 48 & $7^{6},9^{10},11^{4},12$\\
14 & 83 & 2 & $6^{2},8^{17},9^{2}$ & 28 & 90 & 720 & $8^{15},10^{6}$\\
\bottomrule
\end{tabular}
\caption{The $28$ graphs with $21$ vertices and five nonpositive eigenvalues. An exponent is the number of vertices of this degree.}
\label{tab:order21}
\end{table}

\section{The conjecture of Elphick and Wocjan}\label{sec:EW}

For a vertex $u$ of a graph let $m(u)$ be the number of vertices that are different from $u$ and not adjacent to $u$.

\begin{lemma}\label{lem:pairs}
Let $G$ be a graph with $n$ vertices and $k(G)\le6$. Then $m(u)\le21$ for every vertex $u$. If $u$ and $u'$ are adjacent and $z(u,u')$ is
the number of vertices that are adjacent to neither of them, then
\[
  0\le z(u,u')\le m(u)+m(u')-(n-23).
\]
\end{lemma}

\begin{proof}
The first statement is Lemma~\ref{lem:nonneighbors} with $f(5)=21$. Let $C$ be the graph on the common neighbors of $u$ and $u'$. By
counting the other $n-2$ vertices we see that $C$ has $n-2-m(u)-m(u')+z(u,u')$ vertices. Consider the subgraph on $u$, $u'$ and $C$. Its
principal submatrix $\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$ for $u$ and $u'$ is its own inverse and has one positive
and one negative eigenvalue. Every vertex of $C$ is adjacent to both $u$ and $u'$, so the Schur complement is $A(C)-2J$, where $J$ is the
matrix with all entries $1$. By (F3) it has at most $5$ nonpositive eigenvalues. Since $2J$ is positive semidefinite, (F1) gives
$k(C)\le5$. So $C$ has at most $f(5)=21$ vertices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:EW}]
The graph $W(7)$ has $28$ vertices and $k(W(7))=6$, so $\NPO(7)\ge29$. Suppose that there is a graph $G$ with $63$ vertices and
$k(G)\le6$. Every vertex has a neighbor, because $m(u)\le21$. By Lemma~\ref{lem:pairs} we have $m(u)+m(u')\ge40$ for adjacent
vertices $u$ and $u'$.

First suppose that there is a vertex $v$ with $m(v)=21$. Every vertex $u$ has a neighbor $u'$, so $m(u)\ge40-21=19$. Let $X$ be the
set of the $21$ non-neighbors of $v$, and $Y$ the set of its $41$ neighbors. A vertex $y\in Y$ is not adjacent to $z(v,y)\le
m(y)+21-40\le2$ vertices of $X$. So there are at most $82$ pairs of non-adjacent vertices $x\in X$, $y\in Y$. Every $x\in X$ has at least
$19$ non-neighbors. One of them is $v$, and the others are in $X$ or $Y$. Hence the numbers of non-neighbors in $X$ of the vertices of
$X$ have a sum of at least $21\cdot18-82=296$, and the sum of the degrees of the graph $H_v$ is at most $21\cdot20-296=124$. But $H_v$ has
$21$ vertices and $k(H_v)\le5$. So it is one of the $28$ graphs in Table~\ref{tab:order21}, and all of them have at least $80$ edges.
This is a contradiction.

Now suppose that $m(u)\le20$ for all vertices $u$. Then $m(u)=20$ for all $u$, and $z(u,u')=0$ for all adjacent $u$ and $u'$. So two
vertices that are both not adjacent to a third vertex are not adjacent to each other. This means that a vertex and its $20$
non-neighbors are pairwise non-adjacent. By (F1) we get $k(G)\ge21$, a contradiction. This proves $\NPO(7)\le63$.

The number $g(n)=\lfloor8(n-1)/(n+8)\rfloor$ is at most $7$, because $8(n-1)/(n+8)=8-72/(n+8)$. For $1\le j\le7$ we have $g(n)\ge j$ if
and only if $n\ge8(j+1)/(8-j)$, that is, if and only if $n\ge3,4,7,10,16,28,64$ for $j=1,\dots,7$. Conjecture~\ref{conj:EW} says that
$k(G)\ge g(n)$ for every graph with $n$ vertices. So it is equivalent to the seven inequalities
\[
  \NPO(1)\le3,\ \ \NPO(2)\le4,\ \ \NPO(3)\le7,\ \ \NPO(4)\le10,\ \ \NPO(5)\le16,\ \ \NPO(6)\le28,\ \ \NPO(7)\le64 .
\]
They follow from \eqref{eq:known}, from Theorem~\ref{thm:main} and from $\NPO(7)\le63$.
\end{proof}

In the companion paper \cite{I} the bound is improved to $\NPO(7)\le50$ in a different way, and there are bounds for larger $k$ as well.

The conjecture itself does not need the list of the $28$ graphs. For $n=64$ the numbers $m(u)$ are at least $20$, and there is a vertex
$v$ with $m(v)=21$, because the vertices with $m(u)=20$ are pairwise non-adjacent. In the same way as above the sum of the degrees of
$H_v$ is at most $21\cdot20-(21\cdot19-42)=63$. But by Lemma~\ref{lem:nonneighbors} all $21$ degrees of $H_v$ are at least
$20-f(4)=5$, a contradiction.

\section{Laplacian eigenvalues}\label{sec:laplace}

The Laplacian matrix of $G$ is $L(G)=D(G)-A(G)$, where $D(G)$ is the diagonal matrix of the degrees. The question about $\NPO$ came from
the following fact \cite[Theorem 6.1]{CFJK}: if $G$ has at least $\NPO(k)$ vertices, then the $k$th largest eigenvalue of $L(G)$ is at
least the $\NPO(k)$th largest degree. The authors show for $k\le5$ that the number $\NPO(k)$ is best possible here, and ask whether this
remains true for larger $k$. For $k=6$ it does.

\begin{proof}[Proof of Theorem~\ref{thm:laplace}]
Let $T$ be the subgraph on $22$ vertices with the largest degrees, and let $M$ be the principal submatrix of $L(G)-d_{22}I$ that belongs to
these vertices. Then $M$ is the sum of $-A(T)$ and a diagonal matrix with nonnegative entries. By Theorem~\ref{thm:main} the matrix $-A(T)$
has at least six nonnegative eigenvalues. By (F1) and (F2) this remains true for $M$ and for $L(G)-d_{22}I$. So $\lambda_6\ge d_{22}$.

For the second statement we attach two new vertices of degree $1$ to each of the $15$ pairs in the graph $W(6)$. In $W(6)$ the points have
the degree $10$ and the pairs the degree $8$. So we get a graph $G$ with $21$ vertices of degree $10$ and $30$ of degree $1$, and
$d_{21}=10$. We show that $L(G)-10I$ has only five nonnegative eigenvalues. Its block for the new vertices is $-9I$. By (F3) it has as
many nonnegative eigenvalues as the Schur complement of this block. This is $-M'$ with $M'=A(W(6))-\frac29E$, where $E$ is the diagonal
matrix with the entries $0$ for the points and $1$ for the pairs. So we have to show that $k(M')=5$.

Let $N$ be the $6\times15$ matrix with the entry $1$ if the point is in the pair and $0$ otherwise, let $J$ be a matrix with all entries
$1$, and $\theta=\frac79$. Then $NN^T=4I+J$, and
\[
  M'=\begin{pmatrix}J-I&N\\ N^T&J+\theta I-N^TN\end{pmatrix}.
\]
The vectors $(0,y)$ with $Ny=0$ form a space of dimension $9$. They satisfy $Jy=0$, so they are eigenvectors with the eigenvalue
$\theta>0$. For a vector $x$ with $6$ coordinates whose sum is $0$ the span of $(x,0)$ and $(0,N^Tx)$ is mapped to itself, with the
matrix $\bigl(\begin{smallmatrix}-1&4\\1&\theta-4\end{smallmatrix}\bigr)$, whose determinant is $-\theta<0$. So each of five independent
choices of $x$ gives one positive and one negative eigenvalue. On the vectors that are constant on the points and on the pairs the
matrix is $\bigl(\begin{smallmatrix}5&5\\2&5+\theta\end{smallmatrix}\bigr)$, which has two positive eigenvalues. So $M'$ has $16$
positive and $5$ negative eigenvalues. (With $\theta=1$ this is a proof that $k(W(6))=5$.)
\end{proof}

\section{Open questions}\label{sec:open}

We know that $29\le\NPO(7)\le50$, where the upper bound is from \cite{I}, but we do not know a graph with $29$ vertices and six
nonpositive eigenvalues. For the method of Section~\ref{sec:search} one would need all graphs with at most five nonpositive eigenvalues,
up to $21$ vertices. There are far more of them than in Table~\ref{tab:lists}, namely $199840$ graphs with $9$ and $4523017$ with $10$
vertices.

By \cite{EKPS} there is a number $k$ with $\NPO(k)>k(k+1)/2+1$. We do not know the smallest one. The companion paper \cite{I} has the
upper bound $2^{O(\sqrt k\log k)}$, all earlier ones are exponential in $k$. Whether there is a polynomial bound is an open problem \cite{AEKPT,EKPS}.

The largest graphs with one, two, three, four and five nonpositive eigenvalues have $2$, $5$, $9$, $15$ and $21$ vertices, and up to
isomorphism there are $1$, $1$, $2$, $2$ and $28$ of them. We have no explanation for the large number at the end.

\section{Programs}\label{sec:programs}

The ancillary files contain all programs and lists. The search consists of the C++ programs \file{lists.cpp}, \file{search.cpp} and
\file{classes.cpp}. The script \file{run\_all.sh} repeats everything. The lists and test (1) of
Section~\ref{sec:results} take less than a minute, and the searches for $n=22$ and $n=21$ about half an hour of processor time each on a
desktop computer (AMD Ryzen 7 5800X). The folder \file{second} contains the second set of programs.

Two programs in Python need no other packages and run for less than a minute each. The program \file{verify.py} uses the method of this
paper for the next smaller problem, from the beginning to the end: it makes the lists of all graphs with $k\le3$ and shows that no graph
with $16$ vertices and exactly two graphs with $15$ vertices have $k\le4$. It also tests the $28$ graphs and the numbers in
Sections~\ref{sec:degree}, \ref{sec:EW} and~\ref{sec:laplace}. The program \file{second\_check.py} shares no code with it. It carries out
the search for $n=22$ and $h=15$ completely, finds for $n=21$ and $h=15$ exactly the graphs 1 to 8 of Table~\ref{tab:order21}, and shows
that no vertex can be added to any of the $28$ graphs without a sixth nonpositive eigenvalue. All programs use exact arithmetic.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full
responsibility for the contents.

\end{document}